\documentclass[11pt]{article}

\usepackage{amsmath,amsthm,amssymb,amsfonts,amscd}
\usepackage{enumitem,array,xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,
    pdftitle={Explicit Asymptotically Good Wozencraft Codes via Matrix Approximation},
    pdfauthor={Venkatesan Guruswami and Shilun Li}}
\usepackage[noabbrev]{cleveref}
\Crefname{subsection}{Subsection}{Subsections}
\Crefname{section}{Section}{Sections}
\Crefname{theorem}{Theorem}{Theorems}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{definition}{Definition}{Definitions}
\Crefname{remark}{Remark}{Remarks}
\Crefname{claim}{Claim}{Claims}
\Crefname{table}{Table}{Tables}
\Crefname{figure}{Figure}{Figures}
\Crefname{equation}{Equation}{Equations}
\crefname{subsection}{subsection}{subsections}
\crefname{section}{section}{sections}
\crefname{theorem}{theorem}{theorems}
\crefname{corollary}{corollary}{corollaries}
\crefname{lemma}{lemma}{lemmas}
\crefname{proposition}{proposition}{propositions}
\crefname{definition}{definition}{definitions}
\crefname{remark}{remark}{remarks}
\crefname{claim}{claim}{claims}
\crefname{table}{table}{tables}
\crefname{figure}{figure}{figures}
\crefname{equation}{equation}{equations}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}

\theoremstyle{plain}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\theoremstyle{definition}
\newtheorem*{definition*}{Definition}
\theoremstyle{plain}
\newtheorem*{corollary*}{Corollary}

\newcounter{algorithm}
\crefname{algorithm}{algorithm}{algorithms}
\Crefname{algorithm}{Algorithm}{Algorithms}
\newenvironment{algorithm}[1]{%
  \par\addvspace{.8\baselineskip}\noindent
  \begin{minipage}{\linewidth}
  \setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
  \refstepcounter{algorithm}
  \hrule height .8pt\vskip 3.5pt
  \textbf{Algorithm \thealgorithm. #1}\par\vskip 3.5pt
  \hrule\vskip 3.5pt\small
}{%
  \par\smallskip\hrule height .8pt
  \end{minipage}\par\addvspace{.8\baselineskip}%
}
\newlist{pseudocode}{enumerate}{1}
\setlist[pseudocode]{label=\arabic*.,ref=\arabic*,font=\footnotesize,
  leftmargin=2.25em,labelsep=.65em,itemsep=.12em,parsep=0pt,partopsep=0pt,topsep=.35em}
\newcommand{\algstep}[1][0]{\item\hspace*{\dimexpr 1.35em*#1\relax}}
\newcommand{\alginput}[1]{\textbf{Input}\quad #1\par}
\newcommand{\algoutput}[1]{\textbf{Output}\quad #1\par}

\newcommand{\F}{\mathbb{F}}

\newcommand{\calB}{\mathcal{B}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\weight}{\operatorname{wt}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\nullity}{\operatorname{null}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\WE}{\mathrm{WE}}
\newcommand{\GV}{\mathrm{GV}}
\newcommand{\Woz}[2]{\calC_{\WE,#1}^{#2}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\E}{\mathbb{E}}

\newcommand{\overF}{\overline{\F}_q}
\newcommand{\dd}{d_{\min}}
\newcommand{\drow}{d_{\mathrm{row}}}
\date{}
\begin{document}
\title{\textbf{Explicit Asymptotically Good Wozencraft Codes via Matrix Approximation}}
\author{
Venkatesan Guruswami\thanks{Departments of EECS and Mathematics, and the Simons Institute for the Theory of Computing, UC Berkeley, Berkeley, CA, 94709, USA. Email: \url{venkatg@berkeley.edu}.}
\and
Shilun Li\thanks{Department of Mathematics, UC Berkeley, Berkeley, CA, 94720, USA. Email: \url{shilun@berkeley.edu}.}
}
\maketitle
\thispagestyle{empty}
\begin{abstract}
Fix a prime power $q$. A rate-$1/2$ Wozencraft code consists of the pairs $(x,\alpha x)$ for $x\in\mathbb{F}_{q^k}$, where both field elements are written in the same $\mathbb{F}_q$-basis of $\mathbb{F}_{q^k}$. Allowing the basis to be chosen as part of the construction, we give a deterministic polynomial-time algorithm that transforms any explicit family of rate-$1/2$ linear codes over $\mathbb{F}_q$ into an explicit family of Wozencraft codes over the same field with at most an $o(1)$ loss in relative distance. In particular, we obtain explicit Wozencraft codes of linear distance over every fixed finite field, and for every square prime power $q\geq 64$, the resulting codes exceed the Gilbert--Varshamov bound at rate $1/2$.

Our main technical result is a matrix approximation theorem over finite fields. Given $A\in\mathrm{GL}_k(\mathbb{F}_q)$ and any $\alpha\in\mathbb{F}_{q^k}$ of degree $k\geq 2$ over $\mathbb{F}_q$, we deterministically construct in polynomial time a permutation matrix $P$ and an $\mathbb{F}_q$-basis $\mathcal{B}$ of $\mathbb{F}_{q^k}$ such that the matrix of multiplication by $\alpha$ in the basis $\mathcal{B}$ agrees with $PA$ on all but $o(k)$ rows. As a consequence, every eigenspace of $AP$ over the algebraic closure has dimension $o(k)$. This resolves an approximate form of J.~G.~Thompson's conjecture (Kourovka Notebook, Problem~16.95), which asks whether one can always achieve dimension at most one.
\vspace{0.2in}
\end{abstract}

\section{Introduction}
\label{sec:introduction}

\subsection{Wozencraft Codes and the Choice of Basis}

Let $q$ be a prime power and let $\calB$ be an ordered $\F_q$-basis of $\F_{q^k}$. Write $[x]_{\calB}\in\F_q^k$ for the coordinate column vector of $x\in\F_{q^k}$ in this basis. For each $\alpha\in\F_{q^k}^{\times}$, the \emph{Wozencraft code} with multiplier $\alpha$ and basis $\calB$ is
\begin{equation}\label{eq:wozencraft}
\Woz{\calB}{\alpha}=\big\{([x]_{\calB},[\alpha x]_{\calB}):x\in\F_{q^k}\big\}\subseteq\F_q^{2k}.
\end{equation}
Varying $\alpha$ while keeping $\calB$ fixed produces the \emph{Wozencraft ensemble}~\cite{massey1963threshold}, a collection of $q^k-1$ linear codes of length $2k$ and dimension $k$ over $\F_q$. Because this ensemble has small size yet good average distance, it played a central role in Justesen's construction of explicit asymptotically good codes~\cite{justesen1972class}.

For any sequence of fixed bases, a uniformly random nonzero multiplier yields a code meeting the asymptotic Gilbert--Varshamov (GV) bound with probability tending to one~\cite{gilbert1952comparison,varshamov1957estimate}. Indeed, each pair $(x,y)$ with $x,y\neq 0$ determines a unique multiplier $\alpha=y/x$. Thus the number of multipliers giving distance less than $d$ is at most the volume of a $q$-ary Hamming ball of radius $d-1$ in $\F_q^{2k}$. For $d=\ceil{2k h_q^{-1}(1/2)}$, where $h_q$ is the $q$-ary entropy function, this volume is $O_q(q^k/\sqrt{k})$ by Stirling's formula, since the shell sizes decrease geometrically as we move inward from radius $d-1$. Despite this simple probabilistic argument, finding a single good multiplier deterministically in time polynomial in $k$ has remained difficult.

Prior deterministic constructions have achieved sublinear distance in specific bases. For prime $q$, Guruswami and Li~\cite{guruswami2025wozencraft} obtained distance $\Omega(\sqrt{k})$ using Sidon sets when $k+1$ is prime and $q$ is a primitive root modulo $k+1$. They worked in the coefficient basis modulo $1+T+\cdots+T^k$. Dubin, Oz, and Ron-Zewi~\cite{dubin2026decoding} gave an efficient algorithm for decoding from $\Omega(\sqrt{k})$ errors by relating Wozencraft codes to double-circulant codes. Both results rely on the algebraic structure of a particular field representation.

In this paper, we ask what distances can be attained when the construction is allowed to specify the basis $\calB$ as well as the multiplier $\alpha$. Throughout, the same basis is used in both halves of \eqref{eq:wozencraft}. To see the significance of this restriction, suppose $M$ represents multiplication by $\alpha$ in a reference basis and the columns of $S\in\GL_k(\F_q)$ are the new basis vectors. The new multiplication matrix is $S^{-1}MS$. Allowing unrelated bases on the two halves would instead yield $S_2^{-1}MS_1$, which can realize any invertible matrix. While permuting the basis vectors merely permutes the coordinates in each half and preserves Hamming distance, a general change of basis can substantially alter the distance. For example, if $\alpha$ has degree $k>1$, then the code in the power basis $(1,\alpha,\ldots,\alpha^{k-1})$ has minimum distance two, witnessed by $(1,\alpha)$.

\subsection{Our Results}
\label{sec:results}

For an $\F_q$-linear code $\calC$, write $\dd(\calC)$ for the minimum Hamming weight of a nonzero codeword. For a $k\times k$ matrix $A$ over $\F_q$, write
\[
\calC(A)=\{(u,Au):u\in\F_q^k\},\qquad d(A)=\dd(\calC(A)),
\]
and let $M_{\calB}(\alpha)\in\F_q^{k\times k}$ denote the matrix satisfying $M_{\calB}(\alpha)[x]_{\calB}=[\alpha x]_{\calB}$ for every $x\in\F_{q^k}$. For matrices $B$ and $C$ of the same size, let $\drow(B,C)$ denote the number of rows in which they differ.

Our main technical result shows that, for any multiplier of full degree, a suitable basis can match almost all the parity coordinates of a given systematic code after a row permutation.

\begin{theorem}[Wozencraft representation]\label{thm:main}
Fix a prime power $q$. There exists a deterministic polynomial-time algorithm that, given $k\geq 2$, $A\in\GL_k(\F_q)$, and an element $\alpha\in\F_{q^k}$ of degree $k$ over $\F_q$, constructs an ordered $\F_q$-basis $\calB$ of $\F_{q^k}$ and a permutation matrix $P$ such that
\[
\drow\big(PA,M_{\calB}(\alpha)\big)\leq r_q(k),
\]
where $r_q(k)=o(k)$ uniformly over all inputs. The permutation $P$ depends only on $A$. In particular, $\dd(\Woz{\calB}{\alpha})\geq d(A)-r_q(k)$.
\end{theorem}

Thus we may prescribe the multiplier before seeing the input code. Equivalently, we may fix any monic irreducible polynomial $p\in\F_q[T]$ of degree $k$ and take $\alpha=T\bmod p$ in $\F_q[T]/(p)$. The construction encodes the dependence on $A$ into the basis $\calB$ and gives no guarantee when the basis is prescribed in advance.

To apply \Cref{thm:main} to an arbitrary rate-$1/2$ linear code, we need a systematic representation whose parity matrix is invertible—equivalently, two disjoint information sets. Although a general rate-$1/2$ code may fail to have two disjoint information sets, we show in \Cref{lem:systematic} that one can shorten such a code and append parity coordinates until this property holds, without decreasing its minimum distance. Combining this reduction with \Cref{thm:main} yields the following transfer theorem. For the statements below, set $r_q(1)=0$.

\begin{theorem}[Transfer of relative distance]\label{thm:transfer}
Fix a prime power $q$. Given a generator matrix of a linear $[2n,n,d]_q$ code, one can deterministically construct in time polynomial in $n$ a Wozencraft code $\Woz{\calB}{\alpha}$ of length $2k$ and dimension $k$ satisfying
\[
d-1\leq k\leq n,\qquad \dd(\Woz{\calB}{\alpha})\geq d-r_q(k).
\]
Consequently, if a family of explicit rate-$1/2$ linear codes over $\F_q$ has relative distance at least $\delta-o(1)$ for some $\delta>0$, then there is an explicit family of rate-$1/2$ Wozencraft codes over $\F_q$ with relative distance at least $\delta-o(1)$.
\end{theorem}

Here and throughout, an \emph{explicit family} is a sequence of codes of unbounded block lengths generated deterministically in time polynomial in the output length. In \Cref{thm:transfer}, we have $k=\Omega(n)$ whenever the input family has positive asymptotic relative distance. Since every Wozencraft code is linear, the two classes of explicit families have the same supremum of attainable relative distances at rate $1/2$.

Let $h_q(z)=z\log_q(q-1)-z\log_q z-(1-z)\log_q(1-z)$ be the $q$-ary entropy function on $[0,1-1/q]$ (with $0\log_q 0=0$), and let $h_q^{-1}$ denote its inverse on this interval. Applying \Cref{thm:transfer} to standard concatenated codes and to algebraic-geometric codes gives the following consequences.

\begin{corollary}\label{cor:gv}
For every fixed prime power $q$, there are explicit Wozencraft codes of rate $1/2$ and positive asymptotic relative distance. Moreover, for every square prime power $q\geq 64$, one can achieve relative distance at least
\[
\frac12-\frac{1}{\sqrt q-1}-o(1),
\]
which strictly exceeds the GV bound $h_q^{-1}(1/2)$ at rate $1/2$.
\end{corollary}

For instance, over $\F_{64}$ the lower bound tends to $5/14\approx 0.357143$, whereas $h_{64}^{-1}(1/2)=0.346205\ldots$. The bound for square alphabets uses explicit algebraic-geometric codes attaining the Tsfasman--Vl\u{a}du\c{t}--Zink (TVZ) bound~\cite{tsfasman1982modular,garcia1996asymptotic,shum2001low}. Over $\F_2$, \Cref{thm:transfer} leaves open the problem of attaining the binary GV bound explicitly, but shows that when the basis may be chosen, this problem is equivalent to attaining the same bound with arbitrary explicit binary linear codes of rate $1/2$.

\subsection{An Approximate Form of a Conjecture of J.~G.~Thompson}
\label{sec:thompson}

A matrix over a field is \emph{cyclic} if its minimal polynomial equals its characteristic polynomial—equivalently, over an algebraic closure there is at most one Jordan block for each eigenvalue. J.~G.~Thompson asked whether for every field $F$ and every $A\in\GL_k(F)$ there exists a permutation matrix $P$ such that $AP$ is cyclic~\cite[Problem~16.95]{kourovka}. Let $\overF$ denote an algebraic closure of $\F_q$. Over a fixed finite field, the row agreement in \Cref{thm:main} yields an algorithmic relaxation of this question.

\begin{corollary}\label{cor:thompson}
Fix a prime power $q$. Given $A\in\GL_k(\F_q)$, one can deterministically find in polynomial time a permutation matrix $P$ such that
\[
\max_{\lambda\in\overF}\dim_{\overF}\ker(AP-\lambda I)\leq 1+r_q(k)=o(k).
\]
\end{corollary}
\begin{proof}
For $k=1$, take $P=I_1$. For $k\geq 2$, construct a monic irreducible polynomial $p$ of degree $k$ over $\F_q$ in deterministic polynomial time~\cite{shoup1990new} and apply \Cref{thm:main} with $\alpha=T\bmod p$. The minimal polynomial of $M=M_{\calB}(\alpha)$ is $p$, since $g(M)$ represents multiplication by $g(\alpha)$ for every polynomial $g$. As $\deg p=k$, the characteristic polynomial is also $p$, so $M$ has simple spectrum over $\overF$ by separability. Since $\rank(PA-M)\leq r_q(k)$, the nullities of $PA-\lambda I$ and $M-\lambda I$ differ by at most $r_q(k)$ for every $\lambda\in\overF$. Finally, $AP=P^{-1}(PA)P$ is similar to $PA$ and therefore has the same eigenspace dimensions.
\end{proof}

This estimate controls the largest eigenspace while leaving open the exact bound of one in Thompson's conjecture. Note that small eigenspaces alone need not imply a minimal polynomial of degree $k-o(k)$. For example, the direct sum of $t$ Jordan blocks of size $t$ at eigenvalue $1$ has order $k=t^2$, yet both its eigenspace dimension and the degree of its minimal polynomial are $t$.

\subsection{Overview of the Proof}

Suppose that after permuting the rows of $A$, we can modify a small number of them to obtain a matrix $M$ with prescribed irreducible characteristic polynomial $p$. The row permutation is a Hamming isometry on the parity coordinates, and each subsequent row change reduces the minimum distance by at most one. Since $M$ has irreducible characteristic polynomial $p$, its action is multiplication by $T\bmod p$ in a suitable basis.

To determine how many row changes suffice, consider the left eigenspaces of $A$. If projection onto a set of coordinates is injective on every left eigenspace, then we can prescribe the characteristic polynomial by modifying only those rows. This follows from the classical pole assignment argument for controllable linear systems~\cite{heymann1968comments}. Taking the union of information sets for the left eigenspaces, with one eigenvalue from each Frobenius orbit, gives a common coordinate set whose size is at most the sum of the geometric multiplicities over all Frobenius orbits. This bound is $o(k)$ whenever every eigenspace has dimension $o(k)$.

The main technical step is to make all eigenspaces small via row permutations. We measure progress by the sum of the squares of their dimensions, counting one eigenvalue per Frobenius orbit. If some eigenspace is large, it yields many Jordan blocks of the same bounded size. From these blocks we extract several disjoint lists of coordinates such that applying the same cyclic shift to all lists reduces the dimension of the target eigenspace by nearly the length of a list. To control the other eigenvalues, we first pass to a common subsequence on which certain resolvent-like matrices are constant on the diagonal, strict upper triangle, and strict lower triangle of each block. Taking a suitable power of the cyclic shift then bounds the increase of every other eigenspace of bounded degree by a constant. The remaining eigenvalues have large Frobenius orbits, so their total contribution to the change in the potential is small.

\paragraph{Organization.}
\Cref{sec:codes} derives \Cref{thm:transfer} and \Cref{cor:gv} from our matrix approximation theorem. In \Cref{sec:representation} we prove \Cref{thm:main} via \Cref{alg:approx}, assuming a procedure for permuting the rows (\Cref{lem:permutation}), and record what a random permutation achieves. We develop the deterministic row-permutation procedure in \Cref{sec:local,sec:selection,sec:descent}, giving its pseudocode in \Cref{alg:permute}. We conclude with open questions in \Cref{sec:questions}. Appendix~\ref{app:growing} presents a separate MDS construction for growing alphabets.

\section{Explicit Wozencraft Codes over Finite Fields}
\label{sec:codes}

For $N\in\mathbb N$, write $[N]=\{1,\ldots,N\}$. We use column vectors for messages, write $\weight(v)$ for the Hamming weight of a vector $v$, and write $A[I,J]$ for the submatrix of $A$ with the indicated ordered rows and columns, using a colon to denote all rows or all columns. An \emph{information set} of a linear code of dimension $n$ is a set of $n$ coordinates on which projection is bijective.

\subsection{Two Disjoint Information Sets}

\begin{lemma}[Two disjoint information sets]\label{lem:systematic}
Given a generator matrix of a linear $[2n,n,d]_q$ code, one can deterministically construct in polynomial time a matrix $A\in\GL_k(\F_q)$ with $d-1\leq k\leq n$ and $d(A)\geq d$.
\end{lemma}

\begin{proof}
Let $J$ index the $2n$ columns of an $n\times 2n$ generator matrix. Replace each zero column by a nonzero column. This cannot decrease the weight of any message's encoding. For $S\subseteq J$, let $\rho(S)$ denote the rank of the columns indexed by $S$.

If the column matroid has two disjoint bases, order them consecutively and put the generator matrix in the form $[I_n\mid A^{\mathsf T}]$ by row operations. Since the columns of the second block form a basis, $A$ is invertible. Otherwise, by the matroid union theorem~\cite{edmonds1965minimum,schrijver2003combinatorial}, the maximum cardinality of a union of two independent sets is
\[
\min_{S\subseteq J}\big(\abs{J\setminus S}+2\rho(S)\big)<2n.
\]
The matroid union algorithm finds either two disjoint bases or a set $S$ witnessing this strict inequality in polynomial time.

In the latter case, shorten the code on $S$ by retaining only the codewords that vanish on $S$ and then deleting the coordinates in $S$. The resulting code has dimension $n'=n-\rho(S)$ and length $\abs{J\setminus S}<2n'$. In particular $n'>0$, and since $S$ is nonempty and has positive rank (as there are no zero columns), we have $n'<n$. Shortening preserves the weights of all retained codewords. Append arbitrary nonzero columns to the generator matrix to bring the length to $2n'$ (which can only increase codeword weights), and repeat the procedure, replacing any zero columns at the start of each iteration.

Each shortening strictly decreases the dimension and leaves it positive. Thus after at most $n-1$ shortenings we obtain an invertible matrix $A$ of order $1\leq k\leq n$ satisfying $d(A)\geq d$. The Singleton bound gives $d\leq k+1$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:transfer} assuming \Cref{thm:main}]
Apply \Cref{lem:systematic} to obtain $A\in\GL_k(\F_q)$. If $k=1$, write $A=(a)$ and take $\alpha=a$ and $\calB=(1)$. Then $\Woz{\calB}{\alpha}=\calC(A)$, so there is no distance loss. For $k\geq 2$, construct a monic irreducible polynomial $p\in\F_q[T]$ of degree $k$ in deterministic polynomial time~\cite{shoup1990new} and apply \Cref{thm:main} with $\alpha=T\bmod p$. In either case, the relative distance is at least
\[
\frac{d-r_q(k)}{2k}\geq\frac{d}{2n}-\frac{r_q(k)}{2k}.
\]
If $d/(2n)\geq\delta-o(1)$ with $\delta>0$, then $k\geq d-1=\Omega(n)$, so $r_q(k)/(2k)=o(1)$. Since $n=O(k)$, the running time, including the construction of the input code, is polynomial in the output length $2k$.
\end{proof}

\subsection{Applying the Transfer Theorem}
\label{sec:bounds}

At rate $1/2$, the asymptotic GV bound on relative distance is $\delta_{\GV}(q)=h_q^{-1}(1/2)$.

\begin{proof}[Proof of \Cref{cor:gv}]
We first construct an explicit input family over every $\F_q$ via standard concatenation~\cite{forney1966concatenated}. For a positive integer $t$, set $N=4\floor{q^{2t}/4}$ and take a Reed--Solomon code over $\F_{q^{2t}}$ of length $N$ and dimension $3N/4$. For the inner code, take a linear $[3t,2t]_q$ code of relative distance at least $h_q^{-1}(1/3)-o(1)$.

For completeness, write $V_q(m,r)=\sum_{i=0}^{r}\binom mi(q-1)^i$ and let $d_t$ be the largest integer such that $q^{2t-1}V_q(3t,d_t-1)<q^{3t}$. Put $r=\floor{3t h_q^{-1}(1/3)}$. The Hamming ball bound gives $V_q(3t,r)\leq q^{3t h_q(r/(3t))}\leq q^t$, so $d_t\geq r+1$. Starting from the zero subspace, repeatedly select a vector at distance at least $d_t$ from the current span. The volume inequality guarantees that such a vector exists until the dimension reaches $2t$. Every newly introduced codeword is a nonzero scalar multiple of the difference between the chosen vector and a word in the preceding span, so the minimum distance remains at least $d_t$. Exhaustive search takes $q^{O(t)}$ time, which is polynomial in the concatenated length $3tN$.

The concatenated code has length $3tN$, dimension $2t\cdot 3N/4$, and distance at least $(N/4+1)d_t$. Its rate is $1/2$ and its relative distance is at least $\tfrac14 h_q^{-1}(1/3)-o(1)$. By \Cref{thm:transfer}, the same lower bound holds for explicit Wozencraft codes.

Now suppose that $q$ is a square and $q\geq 64$. The Garcia--Stichtenoth tower~\cite{garcia1996asymptotic} provides curves with $N$ evaluation points and an additional rational point $Q$ such that $N\to\infty$ and $g/N\leq 1/(\sqrt q-1)+o(1)$, where $g$ is the genus. Discarding one evaluation point if necessary, we may assume $N$ is even. Set $a=N/2+g-1$. For large $N$ we have $2g-2<a<N$, so evaluation of the Riemann--Roch space $L(aQ)$ is injective and yields a code of dimension $a+1-g=N/2$ and minimum distance at least $N-a$. Using the standard point at infinity and the split evaluation points in the tower, the algorithm of Shum et al.~\cite{shum2001low} constructs a generator matrix in polynomial time. Applying \Cref{thm:transfer} gives the asserted relative distance.

To compare this bound with the GV bound at rate $1/2$, set $s=\sqrt q$ and $z_s=1/2-1/(s-1)$, and write $H(z)=-z\ln z-(1-z)\ln(1-z)$. Then
\[
\big(h_{s^2}(z_s)-1/2\big)\ln(s^2)
=H(z_s)+z_s\ln(1-s^{-2})-\frac{2\ln s}{s-1}.
\]
For $s\geq 8$, we have $5/14\leq z_s<1/2$. Since $H$ is increasing on this interval, $\ln(1-s^{-2})<0$, and $(\ln s)/(s-1)$ is decreasing in $s$, the right-hand side is at least
\[
H(5/14)+\tfrac12\ln(63/64)-\tfrac27\ln 8>0.
\]
Hence $z_s>\delta_{\GV}(s^2)$ for every $s\geq 8$.
\end{proof}

\begin{remark}
The comparison depends on the rate. At $q=49$, the TVZ bound at rate $1/2$ is $1/3$, whereas $h_{49}^{-1}(1/2)=0.337503\ldots$, so this argument does not exceed the GV bound at $q=49$.
\end{remark}

\begin{remark}[A quadratic subfield]
One can obtain linear distance without \Cref{thm:main} at the cost of halving the relative distance. Given $A\in\GL_m(\F_q)$, choose $\omega\in\F_{q^2}\setminus\F_q$ and write $\omega^2=a\omega+b$ with $a,b\in\F_q$ and $b\ne 0$. Let $v=(v_1,\ldots,v_m)$ be a power basis of $\F_{q^{2m}}$ over $\F_{q^2}$~\cite{shoup1990new}. Then $\calB=(v,\omega vA)$ is an $\F_q$-basis in which multiplication by $\omega$ acts as
\[
(x,y)\longmapsto (bAy,A^{-1}x+ay).
\]
If $y\ne 0$, the blocks $y$ and $bAy$ have total weight at least $d(A)$. If $y=0$, writing $x=Au$ gives the codeword $(Au,0,0,u)$. Thus $\Woz{\calB}{\omega}$ has parameters $[4m,2m,d(A)]_q$.
\end{remark}

\section{Realizing a Systematic Code by Field Multiplication}
\label{sec:representation}

We work over $\F_q$ unless otherwise specified and write $e_1,\ldots,e_k$ for the standard basis of $\F_q^k$. For each monic irreducible polynomial $f\in\F_q[T]$, put
\[
K_f=\F_q[T]/(f),\qquad \lambda_f=T\bmod f,\qquad
m_f(A)=\dim_{K_f}\ker(A-\lambda_f I).
\]
The roots of $f$ are Frobenius conjugates, so each has geometric multiplicity $m_f(A)$, taken to be zero if $f$ does not divide the characteristic polynomial of $A$. Bounding geometric multiplicities by algebraic multiplicities and summing over all monic irreducibles, one per Frobenius orbit, gives
\begin{equation}\label{eq:degree}
\sum_f(\deg f)m_f(A)\leq k.
\end{equation}

\subsection{Prescribing the Characteristic Polynomial}

\begin{lemma}[Prescribing the characteristic polynomial]\label{lem:feedback}
Given $A\in\F_q^{k\times k}$ and a monic polynomial $p\in\F_q[T]$ of degree $k$, one can construct a matrix $M\in\F_q^{k\times k}$ with characteristic polynomial $p$ and $\drow(A,M)\leq\sum_f m_f(A)$. For fixed $q$, the construction is deterministic and runs in polynomial time.
\end{lemma}

\begin{proof}
The left and right $\lambda_f$-eigenspaces have the same dimension since transposition preserves rank. For each $f$ with $m_f(A)>0$, choose $m_f(A)$ coordinates on which projection of the left $\lambda_f$-eigenspace is injective, by selecting independent columns of a matrix whose rows form a $K_f$-basis of that eigenspace. Let $J$ be the union of these coordinate sets and put $U=\spn_{\F_q}\{e_i:i\in J\}$. We claim that
\begin{equation}\label{eq:reach}
U+AU+\cdots+A^{k-1}U=\F_q^k.
\end{equation}
By Cayley--Hamilton, this sum is $A$-invariant. If it were a proper subspace, its annihilator over $\overF$ would be a nonzero invariant subspace for right multiplication by $A$ on row vectors, and would therefore contain a nonzero left eigenvector vanishing on $J$. This contradicts the choice of $J$, since injectivity is preserved under field extension and Frobenius conjugation.

We now apply the pole assignment argument~\cite{heymann1968comments} to control the support of the row changes. Choose $0\neq v_1\in U$. Having constructed linearly independent vectors $v_1,\ldots,v_i$ with $v_{j+1}=Av_j+u_j$ and $u_j\in U$ for $j<i$, pick $u_i\in U$ such that $Av_i+u_i$ is outside $\spn\{v_1,\ldots,v_i\}$. If no such $u_i$ exists for some $i<k$, then $\spn\{v_1,\ldots,v_i\}$ contains both $Av_i$ and $U$, and hence also every $Av_j=v_{j+1}-u_j$ for $j<i$. Thus it is a proper $A$-invariant subspace containing $U$, contradicting \eqref{eq:reach}. By the same reasoning, it suffices to test $u_i=0$ and the basis vectors of $U$.

Define $F\in\F_q^{k\times k}$ by $Fv_i=u_i$ for $i<k$ and $Fv_k=0$, and set $B=A+F$. Then $B^{i-1}v_1=v_i$ for all $i\in[k]$. For any row vector $a\in\F_q^{1\times k}$, the matrix determinant lemma gives
\[
\det(TI-B-v_1a)=\det(TI-B)-a\,\adj(TI-B)v_1.
\]
The map $a\mapsto a\,\adj(TI-B)v_1$ is linear into the $k$-dimensional space of polynomials of degree less than $k$. If $a\,\adj(TI-B)v_1=0$, then $a(TI-B)^{-1}v_1=0$. Expanding $(TI-B)^{-1}=\sum_{j\geq 0}B^jT^{-j-1}$ as a formal power series in $T^{-1}$ yields $aB^jv_1=0$ for $0\leq j<k$, so $a=0$ because $v_1,\ldots,v_k$ form a basis. By dimension, this linear map is bijective. Solving the resulting linear system for $a$ so that $\det(TI-B-v_1a)=p(T)$ and setting $M=B+v_1a$, we observe that both $F$ and $v_1a$ have image contained in $U$, so $M$ differs from $A$ only in the rows indexed by $J$.

Factoring the characteristic polynomial takes deterministic polynomial time for fixed $q$~\cite{berlekamp1967factoring}. Each extension $K_f$ has degree at most $k$, and the remaining steps are polynomial-time linear algebra and polynomial arithmetic.
\end{proof}

\subsection{The Row Permutation Lemma and Matrix Approximation}

The first step in our construction depends only on $A$. We state its guarantee here and defer the algorithm and its analysis to \Cref{sec:descent}.

\begin{lemma}[Row permutation]\label{lem:permutation}
Fix a prime power $q$. On input $A\in\GL_k(\F_q)$, \Cref{alg:permute} runs in deterministic polynomial time and returns a permutation matrix $P$ such that
\[
\max_f m_f(PA)=o(k)
\]
uniformly over all input matrices as $k\to\infty$.
\end{lemma}

Once the rows have been permuted, \Cref{lem:feedback} lets us prescribe the characteristic polynomial of the parity matrix. We then recover a basis for the given multiplier from a cyclic vector of the modified matrix.

\begin{algorithm}{Matrix Approximation}\label{alg:approx}
\alginput{$k\geq 2$, $A\in\GL_k(\F_q)$, and $\alpha\in\F_{q^k}$ of degree $k$ over $\F_q$.}
\algoutput{A permutation matrix $P$ and an ordered $\F_q$-basis $\calB$ of $\F_{q^k}$.}
\begin{pseudocode}
\algstep $P\gets$ the permutation returned by \Cref{alg:permute} on input $A$.
\algstep $B\gets PA$.
\algstep Compute the minimal polynomial $p$ of $\alpha$ over $\F_q$.
\algstep Apply \Cref{lem:feedback} to $(B,p)$ to obtain $M$ with characteristic polynomial $p$.
\algstep Set $v\gets e_1$ and $K\gets (v,Mv,\ldots,M^{k-1}v)$.
\algstep $\calB\gets (1,\alpha,\ldots,\alpha^{k-1})K^{-1}$.
\algstep \textbf{return} $(P,\calB)$.
\end{pseudocode}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:main}]
Assume \Cref{lem:permutation}. For $k\geq 2$, let $P_A$ denote the output of \Cref{alg:permute} on $A$ and define
\[
r_q(k)=\max_{A\in\GL_k(\F_q)}\sum_f m_f(P_A A).
\]
For a positive integer $D$, let $N_q(D)$ be the number of monic irreducible polynomials of degree at most $D$ in $\F_q[T]$. Splitting the sum at degree $D$ and using \eqref{eq:degree} for the higher degrees gives, with $P=P_A$,
\[
\sum_f m_f(PA)
\leq N_q(D)\max_f m_f(PA)+\frac{k}{D+1}.
\]
Taking the maximum over $A$ and using the uniform bound in \Cref{lem:permutation} gives $\limsup_{k\to\infty}r_q(k)/k\leq 1/(D+1)$ for every fixed $D$. Letting $D\to\infty$ proves $r_q(k)=o(k)$. By \Cref{lem:feedback}, the matrix $M$ constructed by \Cref{alg:approx} therefore satisfies $\drow(PA,M)\leq r_q(k)$.

To see why $K$ is invertible, observe that a dependence among its columns would give $g(M)v=0$ for a nonzero polynomial $g$ of degree less than $k$. Since $p$ is irreducible, $\gcd(g,p)=1$, so $p(M)=0$ implies that $g(M)$ is invertible. This contradicts $v\ne 0$. Define the $\F_q$-linear map $\psi:\F_q^k\to\F_{q^k}$ by $\psi(M^iv)=\alpha^i$ for $0\leq i<k$. The relations $p(M)=0$ and $p(\alpha)=0$ give $\psi(Mu)=\alpha\psi(u)$ for every $u\in\F_q^k$. The coordinate matrix of $\psi$ in the standard basis of the domain and the power basis of the codomain is $K^{-1}$. Thus the algorithm returns $\calB=(\psi(e_1),\ldots,\psi(e_k))$, and $M_{\calB}(\alpha)=M$.

The permutation is computed before the algorithm uses $\alpha$. Given the input field in a polynomial basis, we compute $p$ by solving for the coefficients of $\alpha^k$ in the basis $1,\alpha,\ldots,\alpha^{k-1}$ over $\F_q$. If $\alpha$ is given as $T\bmod p$, this step is unnecessary. The two lemmas and the remaining linear algebra give a deterministic running time polynomial in $k$ for fixed $q$.

Finally, for each $u\in\F_q^k$, the vectors $Mu$ and $PAu$ can differ only on the modified rows, so
\[
\weight(u)+\weight(Mu)\geq\weight(u)+\weight(PAu)-r_q(k)=\weight(u)+\weight(Au)-r_q(k).
\]
Taking the minimum over nonzero $u$ completes the proof.
\end{proof}

\subsection{What a Random Permutation Gives}
\label{sec:random}

Before constructing the deterministic permutation in \Cref{lem:permutation}, we record a short counting argument showing why a good permutation exists. Fix $A\in\GL_k(\F_q)$. Let $P$ be a uniformly random permutation matrix and fix a monic irreducible $f\neq T$ of degree $d$. For a vector $x\in K_f^k$, let $\mathcal O(x)$ be its orbit under coordinate permutations. Since $\lambda_f P x$ is uniform on $\lambda_f\mathcal O(x)$, we have
\[
\E_P (q^d)^{m_f(P^{-1}A)}
=\sum_{x\in K_f^k}\Pr_P[Ax=\lambda_f P x]
\leq \sum_{x\in K_f^k}\frac{1}{\abs{\mathcal O(x)}}
\leq(k+1)^{q^d}.
\]
Here the sum of reciprocal orbit sizes counts the number of orbits, and each orbit is determined by the multiplicities of the $q^d$ possible coordinate values. Jensen's inequality gives $\E_P m_f(P^{-1}A)\leq q^d\log_q(k+1)/d$. Setting $D=\floor{(\log_q k)/3}$ and bounding the number of irreducibles of degree $d$ by $q^d$, we obtain
\[
\E_P\sum_f m_f(P^{-1}A)
\leq \log_q(k+1)\sum_{d=1}^D\frac{q^{2d}}{d}+\frac{k}{D+1}
=O_q\left(\frac{k}{\log k}\right),
\]
where $m_T=0$ by invertibility. The deterministic algorithm developed in the next three sections achieves an $o(k)$ bound without matching this quantitative rate.

\section{How a Permutation Changes an Eigenspace}
\label{sec:local}

To prove \Cref{lem:permutation}, we track the integer-valued potential
\begin{equation}\label{eq:potential}
\Phi(A)=\sum_f m_f(A)^2
\end{equation}
and apply successive row permutations that strictly decrease it. We will show that our algorithm always finds a decreasing move whenever some $m_f(A)$ is at least $\varepsilon k$ and $k$ is sufficiently large in terms of $q$ and $\varepsilon$. Importantly, the algorithm itself does not need to know $\varepsilon$.

\subsection{A Nullity Formula}
\label{sec:nullity}

Fix a monic irreducible $f\neq T$ and abbreviate $K=K_f$, $\lambda=\lambda_f$, $M=A-\lambda I$, and $m=m_f(A)$. Let the columns of $R\in K^{k\times m}$ and the rows of $L\in K^{m\times k}$ be bases of the right and left kernels of $M$, respectively. Choose a generalized inverse $G\in K^{k\times k}$ satisfying $MGM=M$. One can compute such a $G$ by solving $Mx=y$ for each vector $y$ in a basis of $\im M$, setting $Gy=x$, and extending by zero on a complementary subspace.

Let $U$ be an ordered list of $s$ distinct coordinates, and let $J$ be the $k\times s$ matrix whose columns are the corresponding standard basis vectors. For a permutation matrix $\Pi$ supported on $U$, write
\[
\Pi=I+J(\Pi_U-I_s)J^{\mathsf T},\qquad
\Delta=\lambda(\Pi_U-I_s),\qquad
G_U=J^{\mathsf T}GJ,\quad R_U=J^{\mathsf T}R,\quad L_U=LJ.
\]

\begin{lemma}\label{lem:nullity}
With the notation above, writing $\nullity$ for the dimension of the kernel over $K$, we have
\begin{equation}\label{eq:nullity}
m_f(\Pi^{-1}A)=
\nullity
\begin{pmatrix}
I_s-G_U\Delta&-R_U\\
L_U\Delta&0
\end{pmatrix}.
\end{equation}
In particular, $m_f(\Pi^{-1}A)\leq m_f(A)+\nullity(I_s-G_U\Delta)$.
\end{lemma}
\begin{proof}
The equation $(A-\lambda\Pi)x=0$ is equivalent to $Mx=J\Delta z$ with $z=J^{\mathsf T}x$. Since $\im M=\ker L$, the right-hand side lies in $\im M$ precisely when $L_U\Delta z=0$. Whenever this holds, every solution of $Mx=J\Delta z$ takes the form $x=GJ\Delta z+Rc$ for a unique $c\in K^m$. Imposing $z=J^{\mathsf T}x$ yields the first block equation in \eqref{eq:nullity}, establishing a linear bijection between the two kernels. The inequality follows by bounding the rank of the $(s+m)\times(s+m)$ block matrix from below by the rank of its top-left $s\times s$ submatrix.
\end{proof}

\subsection{Many Short Jordan Blocks}
\label{sec:jordan}

For the target irreducible factor $f$ whose multiplicity we wish to decrease, we make a specific choice of $G,L,R$. Using the Fitting decomposition $K^k=\ker M^k\oplus\im M^k$, take $G$ to be the inverse of $M$ on $\im M^k$. On each nilpotent Jordan block of length $\ell$ with basis $w_1,\ldots,w_\ell$ satisfying $Mw_1=0$ and $Mw_i=w_{i-1}$ for $i>1$, set
\[
Gw_i=w_{i+1}\quad(1\leq i<\ell),\qquad Gw_\ell=0.
\]
Take the columns of $R$ to be the first vectors $w_1$ of these blocks, and the rows of $L$ to be the coordinate functionals corresponding to the last vectors $w_\ell$ in this direct sum. Then $MGM=M$ and
\begin{equation}\label{eq:jordan}
\rank(LG^{h-1}R)=\#\{\text{nilpotent Jordan blocks of length exactly }h\},
\end{equation}
since on a block of length $\ell$ the corresponding diagonal entry of $LG^{h-1}R$ is $1$ if $\ell=h$ and $0$ otherwise, and the off-diagonal entries vanish. All matrices are expressed back in the standard coordinates before we select rows or columns. Both the decomposition and a Jordan basis for the nilpotent part can be computed by linear algebra over $K$, with no splitting field for the remaining eigenvalues required.

If $m\geq\varepsilon k$ and $H=\ceil{2/\varepsilon}$, then at most $k/(H+1)$ of the $m$ Jordan blocks can have length greater than $H$. By averaging over the remaining lengths, there exists $h\leq H$ such that
\begin{equation}\label{eq:many}
\rank(LG^{h-1}R)\geq\frac{\varepsilon k}{2H}.
\end{equation}
We next convert this rank lower bound into a suitable coordinate permutation.

\section{Selecting Coordinates for a Common Shift}
\label{sec:selection}

Fix the target factor $f\neq T$ and the matrices $L,G,R$ from \Cref{sec:local}. Our goal is to select disjoint ordered lists of coordinates $U_1,\ldots,U_h$ of equal size $b$ such that the matrices linking consecutive lists have rank close to $b$, while every matrix linking lists in the forward direction across a gap has small rank. These properties will produce a block upper triangular matrix in the proof of \Cref{lem:gain}. We also need to control the remaining irreducible factors after restricting all lists to a common subsequence.

\subsection{Chains of Coordinate Sets}

\begin{definition}\label{def:chain}
A \emph{chain} of length $h$ and width $w$ consists of ordered sets $S_1,\ldots,S_h\subseteq[k]$, each of cardinality $w$, such that all of the matrices
\begin{equation}\label{eq:chain}
 R[S_1,:],\quad G[S_2,S_1],\quad\ldots,\quad G[S_h,S_{h-1}],\quad L[:,S_h]
\end{equation}
have rank $w$. Different sets in the chain may overlap. Let $c(S_1,\ldots,S_h)$ be the largest of the following quantities, taking the maximum of an empty list to be zero.
\begin{equation}\label{eq:shortcuts}
\begin{array}{ll}
\rank R[S_j,:] & 1<j\leq h,\\
\rank L[:,S_i] & 1\leq i<h,\\
\rank G[S_j,S_i] & 1\leq i<j-1\leq h-1,\\
\abs{S_i\cap S_j} & 1\leq i<j\leq h.
\end{array}
\end{equation}
In particular, $c(S_1)=0$ for any chain of length one.
\end{definition}

\begin{lemma}[Constructing and shortening chains]\label{lem:shorten}
Given $h\in[k]$ with $w=\rank(LG^{h-1}R)>0$, one can deterministically construct a chain of length $h$ and width $w$ in polynomial time. Given any chain with $c=c(S_1,\ldots,S_h)>0$, one can deterministically construct a strictly shorter chain of width $c$ in polynomial time.
\end{lemma}
\begin{proof}
Select a nonsingular $w\times w$ minor of $LG^{h-1}R$. At the rightmost intermediate index, write this minor as $\det(XY)$, where $X$ consists of the selected rows of $LG^{h-1}$ and $Y$ of the selected columns of $R$. By Cauchy--Binet, there exists a $w$-set $S_1$ for which both $X[:,S_1]$ and $Y[S_1,:]$ are nonsingular. Such a set is a common basis of the column matroid of $X$ and the row matroid of $Y$, and can be found via the deterministic matroid intersection algorithm~\cite{schrijver2003combinatorial}. For $h>1$, factor $X[:,S_1]$ as the selected rows of $LG^{h-2}$ times $G[:,S_1]$. Repeating the same argument selects $S_2,\ldots,S_h$, with the last step giving a nonsingular minor of $L[:,S_h]$. For $h=1$, the initial choice of $S_1$ already suffices.

To shorten a chain, choose an occurrence of the maximum $c$ in \eqref{eq:shortcuts}. In the first case, take $c$ independent rows of $R[S_j,:]$ and start the new chain at $S_j$. In the second case, take $c$ independent columns of $L[:,S_i]$ and end the new chain at $S_i$. In the third case, take a nonsingular $c\times c$ minor of $G[S_j,S_i]$ and omit the intervening sets. In the fourth case, replace $S_i,\ldots,S_j$ by the single set $S_i\cap S_j$. In every case, extend the chosen subsets outwards through the retained portion of the chain. This is possible because any $c$ prescribed rows of an invertible square matrix can be completed to a nonsingular $c\times c$ minor by selecting columns, and conversely. At the two ends, any subset of the originally independent rows or columns remains independent.
\end{proof}

For each initial chain, \Cref{alg:permute} tests the current chain before shortening it by \Cref{lem:shorten}. This continues until a permutation decreases the potential or the chain with $c=0$ has also been tested. The next subsection describes how to extract the coordinate lists for each test.

\subsection{Restriction to Common Subsequences}

The next lemma lets us restrict the lists to any common subsequence of length $b$ while keeping the rank of each consecutive link at least $b-1$.

\begin{lemma}[Selecting pairs]\label{lem:pairs}
Given a matrix $B$ of rank $r\geq 1$ over a field of size $Q$, one can deterministically find in polynomial time $t\geq\log_Q r$ pairs $(i_1,j_1),\ldots,(i_t,j_t)$, with distinct row indices and distinct column indices, such that
\[
\rank (B_{i_a,j_b})_{a,b\in I}\geq \abs I-1
\qquad\text{for every nonempty }I\subseteq[t].
\]
\end{lemma}
\begin{proof}
If $r=1$, return a single pair indexing a nonzero entry. Otherwise start with $r$ independent rows of $B$. While at least two rows remain, choose a column on which the remaining rows are not constant, partition those rows by their entry in this column, keep a largest class, and record a pair consisting of one row outside this class and the chosen column. Previously chosen columns are constant on the surviving rows and are never chosen again. Because at least a $1/Q$ fraction of the rows survive each step and we stop at one row, we obtain $t\geq\log_Q r$ pairs.

Now take any subsequence of $b$ pairs in their original order. In each column of the resulting $b\times b$ submatrix, all entries strictly below the diagonal are equal and differ from the diagonal entry whenever such entries exist. For $b\geq 2$, simultaneously subtract row $i+1$ from row $i$ for $1\leq i<b$. The leading $(b-1)\times(b-1)$ submatrix is then upper triangular with nonzero diagonal, so the original submatrix has rank at least $b-1$. For $b=1$ the bound is immediate.
\end{proof}

For an integer $D\geq 1$, let $\calI_D$ be the set of monic irreducible polynomials other than $T$ of degree at most $D$. For each $g\in\calI_D$, choose $G_g$ as in \Cref{sec:nullity} for $A-\lambda_g I$. This includes polynomials $g$ not dividing the characteristic polynomial, for which $G_g=(A-\lambda_g I)^{-1}$. For the target factor $f$, use the specific matrix $G_f=G$ fixed in \Cref{sec:jordan}.

\begin{lemma}[Selecting coordinate lists]\label{lem:lists}
Let $f\in\calI_D$. Given $L,G,R$, the matrices $(G_g)_{g\in\calI_D}$, and a chain $(S_1,\ldots,S_h)$ of width $w$ with $c(S_1,\ldots,S_h)\leq C$, one can deterministically construct disjoint ordered lists $U_i\subseteq S_i$ of a common size $b$ satisfying the following three conditions.
\begin{enumerate}[label=(\roman*)]
\item\label{it:ends} $R[U_1,:]$ and $L[:,U_h]$ have rank $b$, and $\rank G[U_{i+1},U_i]\geq b-1$ for every $1\leq i<h$.
\item\label{it:skips} The ranks in the first three lines of \eqref{eq:shortcuts}, with $S_i$ replaced by $U_i$, are at most $C$.
\item\label{it:homogeneous} For each $g\in\calI_D$ and every $i,j\in[h]$, the matrix $G_g[U_i,U_j]$ is constant on its diagonal, on its strict upper triangle, and on its strict lower triangle. (The three constants may differ and may depend on $g,i,j$.)
\end{enumerate}
For fixed $q,D,h,C$, the output size $b$ tends to infinity uniformly as $w\to\infty$. (The procedure may return empty lists for small $w$.) Given the matrices, the running time is polynomial in $k,h$, and the total size of the data for $\calI_D$.
\end{lemma}
\begin{proof}
\emph{Step 1. Removing overlapping coordinates.} Delete from every set $S_i$ all coordinates that also occur in another set. At most $(h-1)C$ indices are removed from any one set. Let $w'$ be the smallest remaining size, so $w'\geq w-(h-1)C$. Truncate the other sets to size $w'$. Each consecutive link loses at most $w-w'$ rows and $w-w'$ columns, so its rank is at least $w-2(w-w')\geq w'-(h-1)C$. Restriction preserves both the independence of the end rows and columns and the upper bounds in \ref{it:skips}.

\emph{Step 2. Preserving the ranks of consecutive links.} Process the links from $S_1$ towards $S_h$ using the truncated sets. At step $i$, the current list in $S_i$ has size $a$, while the next set still has size $w'$. Restrict the link $G[S_{i+1},S_i]$ to these $a$ columns. Its rank is at least $a-(h-1)C$ since we have removed $w'-a$ columns. If the rank is zero, return empty lists. Otherwise apply \Cref{lem:pairs} to the restricted matrix. The recorded columns select and reorder a sublist of the current list in $S_i$, and the paired rows form the new list in $S_{i+1}$. Apply the same restriction and reordering of positions to every earlier list. For each earlier link the paired rows and columns are restricted to the same subset of positions, so the bound in \Cref{lem:pairs} still holds on every subset of the retained positions. Reordering these positions merely permutes the corresponding rows and columns.

For fixed $q,D,h,C$, the field size is at most $q^D$ and there are at most $h-1$ steps. At each step, $a\to\infty$ implies that the next list size tends to infinity by \Cref{lem:pairs}, so the resulting common size tends to infinity uniformly with $w$. (When $h=1$, we start directly with the single list.)

\emph{Step 3. Extracting a common homogeneous subsequence.} To enforce \ref{it:homogeneous}, let $V_a$ be the ordered $h$-tuple of coordinates at position $a$ across the lists. Color each position $a$ by the tuple of matrices $(G_g[V_a,V_a])_{g\in\calI_D}$, and color each pair $a<b'$ by the tuple
\[
\big(G_g[V_a,V_{b'}],\,G_g[V_{b'},V_a]\big)_{g\in\calI_D}.
\]
When $q,D,h$ are fixed, there are boundedly many vertex and pair colors. If at most one position remains, return empty lists. Otherwise restrict to a largest vertex color class, again returning empty lists if its size is one. While at least two positions remain, record the first one, partition its later neighbors by their pair color with it, and continue with a largest class, recording the chosen color. If there are $R_0$ possible pair colors and $u\geq 2$ positions before a step, at least $(u-1)/R_0\geq u/(2R_0)$ positions remain, so the number of recorded positions tends to infinity with the starting size. Retaining the recorded positions that share a most frequent recorded color, in their original order, ensures that every pair in this subsequence has that same color, since its later endpoint survived the selection at its earlier endpoint.

This common subsequence satisfies \ref{it:homogeneous} and preserves \ref{it:ends} and \ref{it:skips}. Because the algorithm only groups tuples that actually occur, no enumeration of the full color space is needed, keeping the running time polynomial.
\end{proof}

\section[A Deterministic Algorithm for Reducing Geometric Multiplicities]{A Deterministic Algorithm for Reducing\\Geometric Multiplicities}
\label{sec:descent}

Let $U_1,\ldots,U_h$ be lists produced by \Cref{lem:lists} with $b>0$, let $U$ be their concatenation, and set $s=hb$. On $b$ coordinates, let $S$ be the cyclic shift $Se_i=e_{i+1}$ with $e_{b+1}=e_1$. Define a permutation $\Pi$ supported on $U$ by
\begin{equation}\label{eq:shift}
\Pi_U=\diag(S^a,\ldots,S^a),\qquad
a=\begin{cases}
3 & \text{if }\operatorname{char}(\F_q)=2,\\
2 & \text{otherwise}.
\end{cases}
\end{equation}
For each nonzero $\lambda$, set $D_\lambda=\lambda(S^a-I_b)$. In \eqref{eq:nullity}, $\Delta$ consists of $h$ diagonal blocks $D_\lambda$, each having nullity $\gcd(a,b)\leq a$, since a vector fixed by $S^a$ is constant on its cycles.

\subsection{Decreasing the Target Multiplicity}

\begin{lemma}\label{lem:gain}
For the target factor $f$ and the parameter $C$ of \Cref{lem:lists}, we have
\[
m_f(\Pi^{-1}A)\leq m_f(A)-b+4h+(h+1)^2C.
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:nullity} with $\lambda=\lambda_f$ and $m=m_f(A)$. Since $R[U_1,:]$ and $L[:,U_h]$ have rank $b$, choose a right inverse $X$ of the former and a left inverse $Y$ of the latter. Multiplying the matrix in \eqref{eq:nullity} on the right by $\diag(I_s,X)$ and on the left by $\diag(I_s,Y)$ produces the $(s+b)\times(s+b)$ matrix
\[
N=\begin{pmatrix}
I_s-G_U\Delta&-R_U X\\
YL_U\Delta&0
\end{pmatrix},
\]
whose rank is a lower bound on that of the original matrix.

View $N$ as an $(h+1)\times(h+1)$ block matrix with blocks of order $b$. Zero out every block in the last block column except the first block $-I_b$, every block in the last block row except the block $D_\lambda$ in column $h$, and every block $(j,i)$ with $j\geq i+2$ in the upper-left $h\times h$ array. By \Cref{lem:lists}\ref{it:skips} and the fact that matrix multiplication cannot increase rank, every zeroed block has rank at most $C$, so the total rank of the modification is at most $(h+1)^2C$.

Moving the last block column to the front yields a block upper triangular matrix with diagonal blocks
\[
-I_b,\quad -G[U_2,U_1]D_\lambda,\quad \ldots,\quad
-G[U_h,U_{h-1}]D_\lambda,\quad D_\lambda
\]
(or just the two end blocks when $h=1$). By \Cref{lem:lists}\ref{it:ends} and the rank inequality for products, each middle block has nullity at most $1+a$. Since a block upper triangular matrix has rank at least the sum of the ranks of its diagonal blocks (as seen by selecting a nonsingular minor in each diagonal block), we obtain
\[
\rank N\geq s+b-(h-1)(1+a)-a-(h+1)^2C\geq s+b-4h-(h+1)^2C.
\]
Subtracting this lower bound from $s+m$, the order of the matrix in \eqref{eq:nullity}, proves the lemma.
\end{proof}

\subsection{Controlling the Remaining Multiplicities}

We next bound the cost of a shift for every factor of degree at most $D$. In \Cref{sec:stopping} we use \eqref{eq:degree} to control the total contribution of the higher-degree factors.

\begin{lemma}\label{lem:cost}
For every $g\in\calI_D$, the permutation $\Pi$ in \eqref{eq:shift} satisfies
\[
m_g(\Pi^{-1}A)\leq m_g(A)+4h^2.
\]
\end{lemma}
\begin{proof}
Work over $K_g$ and set $\lambda=\lambda_g$. By \Cref{lem:nullity}, it suffices to bound the nullity of $I_s-G_g[U,U]\Delta$. By \Cref{lem:lists}\ref{it:homogeneous}, each $b\times b$ block $B$ of $G_g[U,U]$ has a constant diagonal $d$, constant strict upper triangle $u$, and constant strict lower triangle $\ell$. For $b=1$ the bound follows immediately from $s=h$, so assume $b\geq 2$.

For $j<b$, column $j$ of $B(S-I)$ is column $j+1$ of $B$ minus column $j$ of $B$. It has entries $u-d$ in row $j$ and $d-\ell$ in row $j+1$, and is zero elsewhere. Thus $B(S-I)$ agrees with $(u-d)I+(d-\ell)S$ outside its last column. Setting $p_a(z)=1+z+\cdots+z^{a-1}$ and multiplying on the right by $p_a(S)$ gives
\begin{equation}\label{eq:blockshift}
B(S^a-I)=\big((u-d)I+(d-\ell)S\big)p_a(S)+E_B,\qquad \rank E_B\leq 1.
\end{equation}
Let $C_0,C_1$ be the $h\times h$ matrices whose $(i,j)$-entries are $u-d$ and $d-\ell$ for the $(i,j)$-block of $G_g[U,U]$. By \eqref{eq:blockshift}, $I_s-G_g[U,U]\Delta$ differs by rank at most $h^2$ from the $hb\times hb$ block matrix $Q(S)$ obtained from the polynomial matrix
\[
Q(z)=I_h-\lambda(C_0+zC_1)p_a(z)
\]
by replacing each polynomial entry $r(z)$ with the $b\times b$ block $r(S)$.

The exponent $a$ in \eqref{eq:shift} is chosen so that $p_a$ has a root $\zeta\neq 1$ over $\overF$, which holds because $a>1$ and $\operatorname{char}(\F_q)\nmid a$. Consequently $Q(\zeta)=I_h$ for every choice of $C_0,C_1$, so $g_0(z)=\det Q(z)$ is a nonzero polynomial of degree at most $ah$. Evaluating the adjugate identity in the commutative algebra $K_g[S]$ gives
\[
\ker Q(S)\subseteq\ker\diag(g_0(S),\ldots,g_0(S)).
\]
The shift $S$ represents multiplication by $z$ on $K_g[z]/(z^b-1)$. Letting $d_0=\gcd(g_0,z^b-1)$, a polynomial is annihilated by $g_0$ in this quotient precisely when it is divisible by $(z^b-1)/d_0$. Hence $\nullity g_0(S)=\deg d_0\leq ah$ (even if the characteristic divides $b$), which implies $\nullity Q(S)\leq ah^2$. Adding the rank error gives $\nullity(I_s-G_g[U,U]\Delta)\leq (a+1)h^2\leq 4h^2$, as required.
\end{proof}

\subsection{The Algorithm and Its Running Time}
\label{sec:algorithm}

For \Cref{lem:permutation}, write $A_0$ for the input and $A=PA_0$ for the current matrix. At each iteration we target an irreducible factor of maximum geometric multiplicity and accept the first shift that decreases $\Phi(A)=\sum_f m_f(A)^2$. We break ties deterministically using the coordinate order and a fixed ordering of the field elements.

\begin{algorithm}{Reducing Geometric Multiplicities}\label{alg:permute}
\alginput{An invertible matrix $A_0\in\GL_k(\F_q)$.}
\algoutput{A permutation matrix $P$ with $\max_f m_f(PA_0)=o(k)$.}
\begin{pseudocode}
\algstep $P\gets I_k$, \quad $A\gets A_0$, \quad $D_{\max}\gets\max\{1,\floor{\log_q k}\}$.
\algstep Set $a\gets 3$ if $\operatorname{char}(\F_q)=2$ and $a\gets 2$ otherwise.
\algstep \textbf{loop}
\algstep[1] Factor the characteristic polynomial of $A$. Choose an irreducible factor $f$ maximizing $m_f(A)$.
\algstep[1] \textbf{if} $\deg f>D_{\max}$ \textbf{then return} $P$.
\algstep[1] Compute $L,G,R$ for $f$ as in \Cref{sec:jordan} and set $G_f\gets G$.
\algstep[1] For each $g\in\calI_{D_{\max}}\setminus\{f\}$, compute $G_g$ as in \Cref{sec:nullity}.
\algstep[1] \textbf{for} $h=1,\ldots,k$ \textbf{do}
\algstep[2] $w\gets\rank(LG^{h-1}R)$.
\algstep[2] \textbf{if} $w=0$ \textbf{then continue} to the next $h$.
\algstep[2] Construct a chain $\mathcal S$ of length $h$ and width $w$ by \Cref{lem:shorten}.
\algstep[2] \textbf{loop}
\algstep[3] Write $\mathcal S=(S_1,\ldots,S_j)$ and set $C\gets c(\mathcal S)$.
\algstep[3] \textbf{for} $D=\deg f,\ldots,D_{\max}$ \textbf{do}
\algstep[4] Apply \Cref{lem:lists} to $\mathcal S$ with $C$ and cutoff $D$ to obtain $U_1,\ldots,U_j$.
\algstep[4] \textbf{if} the lists are empty \textbf{then continue} to the next $D$.
\algstep[4] Form $\Pi$ by shifting each $U_i$ cyclically by $a$ positions as in \eqref{eq:shift}.
\algstep[4] \textbf{if} $\Phi(\Pi^{-1}A)<\Phi(A)$ \textbf{then}
\algstep[5] $(A,P)\gets(\Pi^{-1}A,\Pi^{-1}P)$.
\algstep[5] \textbf{restart the outermost loop}.
\algstep[4] \textbf{end if}
\algstep[3] \textbf{end for}
\algstep[3] \textbf{if} $C=0$ \textbf{then break} out of the chain loop.
\algstep[3] Replace $\mathcal S$ by a shorter chain of width $C$ using \Cref{lem:shorten}.
\algstep[2] \textbf{end loop}
\algstep[1] \textbf{end for}
\algstep[1] \textbf{return} $P$.
\algstep \textbf{end loop}
\end{pseudocode}
\end{algorithm}

The simultaneous update preserves $A=PA_0$. Each cutoff uses the full current chain $\mathcal S$. If no shift succeeds, we shorten that chain whenever $C>0$. The final chain with $C=0$ is also tested. The algorithm needs neither an accuracy parameter nor the thresholds used in the analysis.

\paragraph{Running time.}
For fixed $q$, there are $O_q(k)$ monic polynomials of degree at most $D_{\max}$. We can therefore enumerate $\calI_{D_{\max}}$ by deterministic factorization and compute all $G_g$ by linear algebra. This includes $g$ that do not divide the current characteristic polynomial, for which $G_g=(A-\lambda_g I)^{-1}$. For each $h$, the algorithm tests at most $h$ chains, each with at most $D_{\max}$ cutoffs. The data supplied to \Cref{lem:lists} have polynomial size, and the procedure groups only tuples that occur. Each evaluation of $\Phi$ requires factoring a degree-$k$ polynomial and computing ranks over extensions of degree at most $k$. Finally, \eqref{eq:degree} gives $0\leq\Phi(A)\leq k^2$. Since $\Phi$ is integer-valued and decreases strictly at every update, there are at most $k^2$ updates. Thus \Cref{alg:permute} runs in deterministic polynomial time.

\subsection{Analysis of the Stopping Condition}
\label{sec:stopping}

\begin{proof}[Proof of \Cref{lem:permutation}]
It remains to bound the multiplicities at termination. Fix $0<\varepsilon\leq 1$. We show that for all sufficiently large $k$, \Cref{alg:permute} cannot stop at a matrix $A$ whose maximizing factor $f$ satisfies $m_f(A)\geq\varepsilon k$. Set
\[
H=\ceil{2/\varepsilon},\qquad D=\ceil{16H/\varepsilon}.
\]
By \eqref{eq:degree}, $\deg f\leq 1/\varepsilon\leq D$. For sufficiently large $k$, we have $D_{\max}\geq D$. Thus the early return based on $\deg f$ is impossible, and the final iteration tests cutoff $D$ on every chain it generates. By \eqref{eq:many}, it also tries an initial chain of length $h\leq H$ and width at least $\varepsilon k/(2H)$.

We first show that one of the tested chains yields a common list size $b$ that is sufficiently large relative to its own parameter $c$. For $j\in[H]$ and $C\geq 0$, define
\[
B_j(C)=\max\left\{2\big(4j+(j+1)^2C\big),\ \ceil{64H^2/\varepsilon}\right\}.
\]
Set $W_0=1$, and recursively choose $W_j\geq W_{j-1}$ large enough that every chain of length $j$, width at least $W_j$, and $c\leq W_{j-1}$ produces list size at least $B_j(W_{j-1})$ at cutoff $D$. For each $C\in\{0,\ldots,W_{j-1}\}$, \Cref{lem:lists} gives a sufficient width for this target size when the algorithm uses that $C$. Taking the maximum of these finitely many widths and $W_{j-1}$ gives $W_j$ depending only on $q$ and $\varepsilon$.

For sufficiently large $k$, the initial chain has width at least $W_H$. At any chain of length $j$ and width at least $W_j$, either $c\leq W_{j-1}$, or the next shortened chain has length $i<j$ and width $c>W_{j-1}\geq W_i$. Since $c=0$ at length one, we eventually reach the first case. The resulting chain of length $j\leq H$ yields lists of size $b\geq B_j(W_{j-1})\geq B_j(c)$. Hence its shift $\Pi$ was tested in the final iteration.

Write $m_g=m_g(A)$ and $m'_g=m_g(\Pi^{-1}A)$ for this candidate. By \Cref{lem:gain} and the choice of $B_j(c)$, we have $m_f-m'_f\geq b/2$, so the target term in the potential decreases by at least
\[
m_f^2-(m'_f)^2\geq \frac b2 m_f\geq \frac{\varepsilon kb}{2}.
\]
For all other factors $g\in\calI_D\setminus\{f\}$, \Cref{lem:cost} and \eqref{eq:degree} bound the total increase by
\[
\sum_{g\in\calI_D\setminus\{f\}}\big((m'_g)^2-m_g^2\big)
\leq 4H^2\sum_g(m'_g+m_g)\leq 8H^2k\leq\frac{\varepsilon kb}{8}.
\]
Since both matrices are invertible, the factor $T$ contributes zero. For $\deg g>D$, the rank inequality gives $\abs{m'_g-m_g}\leq jb$ because $\Pi$ affects at most $jb$ rows. Applying \eqref{eq:degree} again yields
\[
\sum_{\deg g>D}\big((m'_g)^2-m_g^2\big)
\leq jb\sum_{\deg g>D}(m'_g+m_g)
\leq \frac{2Hbk}{D+1}\leq \frac{\varepsilon kb}{8}.
\]
Combining these bounds gives $\Phi(\Pi^{-1}A)-\Phi(A)\leq-\varepsilon kb/4<0$, contradicting termination. Since the threshold on $k$ depends only on $q$ and $\varepsilon$, this proves the uniform bound of \Cref{lem:permutation} and completes the proof of \Cref{thm:main}.
\end{proof}

\section{Further Questions}
\label{sec:questions}

The proof of \Cref{thm:main} relies on the freedom to choose the basis. For a prescribed coefficient basis, even obtaining linear distance via a deterministic choice of the multiplier remains open. Can one still achieve positive relative distance if the construction must choose a normal basis?

The random permutation argument in \Cref{sec:random} gives an expected row loss of $O_q(k/\log k)$, whereas our deterministic proof uses repeated restrictions to common subsequences. Can one obtain a deterministic loss of $O_q(k/\log k)$, or even $O_q(1)$? A related question is whether one can reduce the largest geometric multiplicity to a constant by a deterministic row permutation. A bound of one would settle J.~G.~Thompson's cyclic-matrix conjecture~\cite[Problem~16.95]{kourovka} over the field in question.

\section*{Provenance and use of AI}
We used ChatGPT 6.3 Astra (OpenAI) to draft the manuscript, including the statements and proofs of the main results. We also used it to check individual proof steps and verify finite examples computationally. We then used Gemini Neon (Google) to refine the exposition in the abstract and introduction. No complete human verification or peer review of this manuscript is claimed.


\clearpage
\appendix

\section{A Direct Multiplier for Growing Alphabets}
\label{app:growing}

When the alphabet is allowed to grow with the dimension, one can retain any basis defined over a smaller field and attain the Singleton bound after extending scalars.

\begin{proposition}\label{prop:mds}
Let $s$ be a prime power, $k\geq 2$, and let $\theta$ have degree $k$ over $\F_s$. Fix any $\F_s$-basis $\calB=(b_1,\ldots,b_k)$ of $\F_{s^k}$. Set $r=k^3+1$ and $q=s^r$, and choose $t$ of degree $r$ over $\F_s$. In the compositum $\F_{q^k}$, take
\[
\alpha=\prod_{j=0}^{k-1}(t-\theta^{s^j})^j.
\]
Then $\calB$ is an $\F_q$-basis of $\F_{q^k}$ and $\Woz{\calB}{\alpha}$ has parameters $[2k,k,k+1]_q$.
\end{proposition}

\begin{proof}
Since $\gcd(k,r)=1$, the extensions of degrees $k$ and $r$ are linearly disjoint over $\F_s$, so $\calB$ remains a basis after extending scalars to $\F_q$. First replace $t$ by an indeterminate $z$. The resulting multiplication matrix $A(z)$ in the basis $\calB$ has entries in $\F_s[z]$ of degree at most $k(k-1)/2$. Put $V=(b_j^{s^i})_{0\leq i<k,\,1\leq j\leq k}$. Applying the $k$ embeddings of $\F_{s^k}$ over $\F_s$ to coefficients while fixing $z$ gives
\[
A(z)=V^{-1}\diag(a_0(z),\ldots,a_{k-1}(z))V,\qquad
a_i(z)=\prod_{j=0}^{k-1}(z-\theta^{s^{i+j}})^j.
\]
Indeed, any square minor of $V$ using cyclically consecutive rows is nonzero. Up to a row permutation and a Frobenius automorphism, it is a Moore determinant on a subset of the basis elements, and a linear dependence among $u$ such rows would yield a nonzero linearized polynomial of degree at most $s^{u-1}$ vanishing on all $s^u$ elements of the $\F_s$-span of the selected basis elements. In particular, $V$ is invertible.

At $z=\theta$, the vanishing orders of the $a_i$ are the residues $-i\bmod k$ in $\{0,\ldots,k-1\}$. For row and column sets $I,J$ of size $u$, Cauchy--Binet gives
\[
\det(A(z)[I,J])=
\sum_{\abs S=u}\det(V^{-1}[I,S])\,\det(V[S,J])\prod_{i\in S}a_i(z).
\]
The unique product of lowest order at $\theta$ occurs for $S=\{0,-1,\ldots,-(u-1)\}\bmod k$. The minor $V[S,J]$ is nonsingular by the consecutive-row property. The complementary minor identity gives $\det(V^{-1}[I,S])=\pm\det(V[S^c,I^c])/\det V$, which is also nonzero since $S^c$ is cyclically consecutive. Here the empty minor has determinant one. Hence the lowest-order term cannot cancel.

Every minor polynomial is therefore nonzero and has degree at most $k^2(k-1)/2<r$. Because $t$ has degree $r$ over $\F_s$, every minor remains nonzero upon specializing $z=t$. A nonzero input of weight $u$ cannot have $u$ zero output positions, as those positions and the input's support would form a singular $u\times u$ minor. This proves minimum distance at least $k+1$, with equality by the Singleton bound.
\end{proof}

For fixed $s$, all fields and the multiplier in \Cref{prop:mds} can be constructed in time polynomial in $k$ using irreducible polynomials of degrees $k$ and $r$ over $\F_s$. Because this specialization argument uses an extension of growing degree, it gives no fixed-alphabet GV result.

\end{document}